\documentclass[a4paper,11pt]{scrartcl}

\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathtools}
\usepackage[margin=1in]{geometry}

\usepackage{hyperref}
\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  urlcolor=cyan,
  citecolor=magenta,
  pdftitle={Classification of small actions of GL\_n(F\_q): a q-analogue of the Jordan-Liebeck theorem},
  pdfauthor={Yotam Shomroni},
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{observation}[theorem]{Observation}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\numberwithin{equation}{section}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\newcommand{\defeq}{\coloneqq}
\newcommand{\pst}[3]{#1_{(#2,#3)}}
\newcommand{\sst}[3]{#1_{\{#2,#3\}}}

\newcommand{\email}[1]{\href{mailto:#1}{\texttt{#1}}}

\title{Classification of small actions of $\GL_n(\F_q)$:\\ a $q$-analogue of the Jordan--Liebeck theorem}
\author{%
  Yotam Shomroni\thanks{%
    Weizmann Institute of Science, Rehovot, Israel. \email{yotam.shomroni@weizmann.ac.il}
  }%
}
\date{December 2026}

\begin{document}

\maketitle

\begin{abstract}
The Jordan--Liebeck theorem describes the subgroups of small index in the
symmetric group $S_n$: up to a few exceptions, each of them lies between the
pointwise stabilizer in $A_n$ and the setwise stabilizer in $S_n$ of a small subset
of $\{1,\ldots,n\}$. We prove an analogue for $\GL_n(\F_q)$. We extend a theorem of
Liebeck to classify the actions of $\GL_n(\F_q)$ on at most $q^{O(n)}$ points. For
$n\ge9$, Liebeck described explicitly, by block matrices, every subgroup of
$\SL_n(\F_q)$ of index less than $q^{2n^2/9}$, up to a subgroup of index dividing
$q-1$. Fix $q$ and an integer $d\ge1$, and let $n$ be large. We show that a point
stabilizer $H$ of a transitive action of $\GL_n(\F_q)$ on at most $q^{dn}$ points
stabilizes two subspaces $A$ and $B$ of $\F_q^n$ with
$\dim A+\dim(\F_q^n/B)\le d$, and that $H$ contains every element of $\SL_n(\F_q)$
that fixes $A$ pointwise and induces the identity on $\F_q^n/B$; the pair $(A,B)$ is
unique. Consequently, every set with such an action maps equivariantly, with fibers
of size at most $q-1$, onto the set of orbits of a subgroup of
$\GL_a(\F_q)\times\GL_b(\F_q)$ on a $\GL_n(\F_q)$-orbit of pairs $(\varphi,\psi)$ of
an injective linear map $\varphi\colon\F_q^a\to\F_q^n$ and a surjective linear map
$\psi\colon\F_q^n\to\F_q^b$, where $a+b\le d$. We also show that, for every integer
$t\ge1$ and for $n$ large also in terms of $t$, the group $\GL_n(\F_q)$ has at most
$C$ orbits on the $t$-tuples of points of such an action, and that one of these
orbits is invariant under permuting the coordinates and contains at least $C^{-1}$
of all $t$-tuples, where $C$ depends only on $q$, $d$ and $t$.
\end{abstract}


\section{Introduction}

For $n\in\Z_{\ge1}$, a subgroup $G$ of the symmetric group $S_n$ and a subset
$\Delta\subseteq\{1,\ldots,n\}$, denote by $G_{(\Delta)}$ and $G_{\{\Delta\}}$
the pointwise and the setwise stabilizer of $\Delta$ in $G$, and let
$A_n\le S_n$ be the alternating group. The Jordan--Liebeck theorem describes the
subgroups of small index in $S_n$ and in $A_n$ in these terms; see
\cite[Theorems~5.2A and~5.2B]{DM96}, attributed in \cite[Section~5.9]{DM96} to
Jordan \cite[pp.~68--75]{Jor70} and Liebeck \cite{Lie83a}. Let $d\in\Z_{\ge1}$. For large $n$
we have $n^d<\binom n{d+1}$, so by \cite[Theorem~5.2B]{DM96} with $r=d+1$, every
subgroup $G\le S_n$ of index at most $n^d$ satisfies
$(A_n)_{(\Delta)}\le G\le(S_n)_{\{\Delta\}}$ for some
$\Delta\subseteq\{1,\ldots,n\}$ with $|\Delta|\le d$; indeed, the exceptions
listed there have index $\frac12\binom n{n/2}>n^d$ or occur only for $n\le8$. The
overgroup $G\cdot(S_n)_{(\Delta)}$ of $G$, in which $G$ has index at most
$[(S_n)_{(\Delta)}:(A_n)_{(\Delta)}]\le2$, is the stabilizer of the orbit of the
inclusion $\Delta\hookrightarrow\{1,\ldots,n\}$ under the group of the restrictions
$g|_\Delta$ for $g\in G$. Hence, for large $n$, every transitive action of $S_n$ on
at most $n^d$ points is, up to replacing the point stabilizer by an overgroup in
which it has index at most $2$, the action of $S_n$ on
the orbits of a subgroup of $S_k$ on the injective maps
$\{1,\ldots,k\}\to\{1,\ldots,n\}$, for some $k\in\Z_{\ge0}$ with $k\le d$.

We prove an analogous statement for the general linear group $\GL_n(\F_q)$,
where $q$ is a prime power, by extending a theorem of Liebeck. In
\cite[Theorem~4.1 and Proposition~5.2]{Lie83}, Liebeck proved, for $n\ge9$, an explicit
description of every subgroup $K\le\SL_n(\F_q)$ of index less than $q^{2n^2/9}$: up to a
subgroup of $K$ of index dividing $q-1$, it is a group of block matrices in a suitable
basis. We state his result below as Theorem~\ref{thm:liebeck}. Its proof uses a theorem of
Kantor \cite[Theorem~1]{Kan79}, by which every irreducible subgroup of $\SL_n(\F_q)$ of
sufficiently small index contains $\SL_n(\F_q)$ or $\operatorname{Sp}_n(\F_q)$ as a normal
subgroup. We extend Liebeck's theorem to a classification of the transitive actions of
$\GL_n(\F_q)$ on at most $c\,q^{dn}$ points, for a real number $c\ge1$, an integer
$d\ge1$ and $n$ large in terms of $q$, $c$ and $d$; every action of $\GL_n(\F_q)$ on at most $c\,q^{dn}$
points is a disjoint union of such transitive actions. What we add to Liebeck's theorem
is explained in Section~\ref{sec:relation}.

Denote $V\defeq\F_q^n$, so that
$\GL(V)=\GL_n(\F_q)$. For a subgroup $H\le\GL(V)$ and subspaces $A,B\le V$,
denote
\begin{align*}
\pst HAB&\defeq\{h\in H : hv=v\text{ for every }v\in A,\text{ and }hv-v\in B\text{ for every }v\in V\},\\
\sst HAB&\defeq\{h\in H : hA=A\text{ and }hB=B\}.
\end{align*}
\begin{theorem}\label{thm:main}
Let $q$ be a prime power, $d\in\Z_{\ge1}$ and $c\ge1$ a real number. There is
$n_0\in\Z_{\ge1}$ such that for every integer $n\ge n_0$ the following holds for
$V=\F_q^n$. For every subgroup $H\le\GL(V)$ of index at most $c\,q^{dn}$, there
are subspaces $A,B\le V$ with $\dim A+\dim(V/B)\le d$ and
\begin{equation}\label{eq:sandwich}
\pst{\SL(V)}AB\le H\le\sst{\GL(V)}AB.
\end{equation}
\end{theorem}

For $n$ large, the pair $(A,B)$ in Theorem~\ref{thm:main} is unique, by
Proposition~\ref{prop:unique} with $H'=H$. For arbitrary subspaces
$A,B\le V$, the group $\pst{\GL(V)}AB$ is the kernel of the action of
$\sst{\GL(V)}AB$ on $A$ and on $V/B$, and
$\pst{\SL(V)}AB$ is the kernel of the determinant on $\pst{\GL(V)}AB$, so it has
index at most $q-1$ in $\pst{\GL(V)}AB$. Hence, for $a\defeq\dim A$ and
$b\defeq\dim(V/B)$, the two groups in \eqref{eq:sandwich} satisfy
\begin{equation}\label{eq:sandwich-index}
[\sst{\GL(V)}AB:\pst{\SL(V)}AB]\le|\GL_a(\F_q)|\cdot|\GL_b(\F_q)|\cdot(q-1)\le(q-1)q^{a^2+b^2},
\end{equation}
a bound that does not depend on $n$. Conversely, let $A,B\le V$ be subspaces with
$a+b\le d$. We show in Observation~\ref{obs:orbit} that
$[\GL(V):\pst{\GL(V)}AB]\le q^{n(a+b)}$; hence every subgroup $H$ satisfying
\eqref{eq:sandwich} satisfies $[\GL(V):H]\le(q-1)q^{dn}$.

\subsection{Transitive actions}

From Theorem~\ref{thm:main} we deduce the following theorem, on the diagonal action
of $\GL(V)$ on $\Omega^t$ for a $\GL(V)$-set $\Omega$ and $t\in\Z_{\ge1}$.
Theorem~\ref{thm:tuples} is used in the forthcoming paper \cite{Sho26} to estimate,
up to constant factors, the expected number of points of $\Omega$ that are fixed by
the image of a finitely generated subgroup of a free group $F$ of finite rank under
a uniformly random homomorphism $F\to\GL(V)$.

\begin{theorem}\label{thm:tuples}
Let $q$ be a prime power, $d,t\in\Z_{\ge1}$, $c\ge1$ a real number, $n_0$ given by
Theorem~\ref{thm:main}, and $n\ge n_0$ an integer with $n>dt$. Let $V=\F_q^n$, and
let $\Omega$ be a transitive $\GL(V)$-set with $|\Omega|\le c\,q^{dn}$. Then
\begin{enumerate}
\item\label{item:few-orbits} the group $\GL(V)$ has at most $q^{d^2t^2+t}$ orbits
on $\Omega^t$;
\item\label{item:large-orbit} there is an orbit $\mathcal O\subseteq\Omega^t$ of
$\GL(V)$ that is invariant under permuting the $t$ coordinates and satisfies
$|\mathcal O|\ge|\Omega|^t/(4q^{d^2t^2+t})$.
\end{enumerate}
\end{theorem}

We now state Theorem~\ref{thm:main} in terms of transitive actions. For
$a,b\in\Z_{\ge0}$, the group $\GL(V)$ acts on $\Hom(\F_q^a,V)\times\Hom(V,\F_q^b)$
by $g\cdot(\varphi,\psi)\defeq(g\varphi,\psi g^{-1})$. The group
$\GL_a(\F_q)\times\GL_b(\F_q)$ acts on the same set by
$(\varphi,\psi)\cdot(\gamma_1,\gamma_2)\defeq(\varphi\gamma_1,\gamma_2^{-1}\psi)$,
for $\gamma_1\in\GL_a(\F_q)$ and $\gamma_2\in\GL_b(\F_q)$. The two actions
commute. Hence, for an orbit $\mathcal O$ of $\GL(V)$ and a subgroup
$\Gamma\le\GL_a(\F_q)\times\GL_b(\F_q)$ that preserves $\mathcal O$, the group
$\GL(V)$ acts transitively on the set $\mathcal O/\Gamma$ of $\Gamma$-orbits in
$\mathcal O$.

\begin{corollary}\label{cor:actions}
Let $q$ be a prime power, $d\in\Z_{\ge1}$, $c\ge1$ a real number, $n_0$ given by
Theorem~\ref{thm:main}, and $n\ge n_0$ an integer. Let $V=\F_q^n$, let $\Omega$ be a
transitive $\GL(V)$-set with $|\Omega|\le c\,q^{dn}$, let $(A,B)$ be a pair given by
Theorem~\ref{thm:main} for a point stabilizer of $\Omega$, and denote
$a\defeq\dim A$ and $b\defeq\dim(V/B)$, so that $a+b\le d$. Then there are an orbit
$\mathcal O$ of
$\GL(V)$ on $\Hom(\F_q^a,V)\times\Hom(V,\F_q^b)$ that consists of pairs
$(\varphi,\psi)$ with $\varphi$ injective and $\psi$ surjective, a subgroup
$\Gamma\le\GL_a(\F_q)\times\GL_b(\F_q)$ that preserves $\mathcal O$, and a
$\GL(V)$-equivariant surjection $\Omega\to\mathcal O/\Gamma$ whose fibers have at
most $q-1$ elements.
\end{corollary}

The following uniqueness statement is used in the proof of Theorem~\ref{thm:main}.
In Example~\ref{ex:functionals}, we also deduce from it that, for the set $\Omega$ of
nonzero linear functionals on $V$ and for $n$ large, there is no surjection as in
Corollary~\ref{cor:actions} with $b=0$.

\begin{proposition}\label{prop:unique}
Let $q$ be a prime power and $d,C\in\Z_{\ge1}$. There is $n_1\in\Z_{\ge1}$ such
that for every integer $n\ge n_1$ the following holds for $V=\F_q^n$. Let
$H,H'\le\GL(V)$ be subgroups and $A,B,A',B'\le V$ subspaces with
$\dim A+\dim(V/B)\le d$ and $\dim A'+\dim(V/B')\le d$, such that $H$ satisfies
\eqref{eq:sandwich} and $\pst{\SL(V)}{A'}{B'}\le H'\le\sst{\GL(V)}{A'}{B'}$. If
$[H:H\cap H']\le C$ and $[H':H\cap H']\le C$, then $A=A'$ and $B=B'$.
\end{proposition}

\begin{example}\label{ex:functionals}
The group $\GL(V)$ acts transitively on the set $\Omega$ of nonzero linear
functionals on $V$ by $g\cdot f\defeq f\circ g^{-1}$, and $|\Omega|=q^n-1$. The
stabilizer $H\defeq\pst{\GL(V)}{0}{\ker f}$ of $f\in\Omega$ satisfies
\eqref{eq:sandwich} with $A=0$ and $B=\ker f\ne V$. For $a\in\Z_{\ge0}$, a subgroup
$\Gamma\le\GL_a(\F_q)$ and $\varphi\in\Hom(\F_q^a,V)$, let
$A'\defeq\varphi(\F_q^a)$. The stabilizer
$H'\defeq\{g\in\GL(V) : g\varphi\in\varphi\Gamma\}$ of the $\Gamma$-orbit of
$\varphi$ contains $\pst{\GL(V)}{A'}V$ and stabilizes $A'$. Let
$d,C\in\Z_{\ge1}$, and let $n_1$ be given by Proposition~\ref{prop:unique}. By
Proposition~\ref{prop:unique} with $B'=V$, if $n\ge n_1$ and $a\le d$, then
$[H:H\cap H']>C$ or $[H':H\cap H']>C$. If a $\GL(V)$-equivariant map from $\Omega$ to
the set of $\Gamma$-orbits in $\Hom(\F_q^a,V)$ maps $f$ to the $\Gamma$-orbit of
$\varphi$, then $H\le H'$, and every non-empty fiber of this map has $[H':H]$ elements.
Hence, for $C=q-1$, if $n\ge n_1$ and $a\le d$, then there is no surjection from
$\Omega$ as in Corollary~\ref{cor:actions} with $b=0$.
\end{example}

\subsection{Relation to Liebeck's theorem and to other results}\label{sec:relation}

Liebeck's theorem holds for indices up to $q^{2n^2/9}$, which are much larger than those
in Theorem~\ref{thm:main}, and we deduce Theorem~\ref{thm:main} from it. For indices at most
$c\,q^{dn}$, we add the following to his theorem.
\begin{itemize}
\item We describe subgroups of $\GL_n(\F_q)$, and not only of $\SL_n(\F_q)$.
\item Liebeck's description uses a basis that depends on the subgroup, and three additive
groups of matrices. We replace them by two subspaces $A$ and $B$, without coordinates, and
prove that the subgroup determines $A$ and $B$.
\item We prove the bound $\dim A+\dim(V/B)\le d$, and, conversely, that every subgroup
satisfying \eqref{eq:sandwich} for such $A$ and $B$ has index at most $(q-1)q^{dn}$.
\item We describe the corresponding actions explicitly, up to equivariant surjections whose
fibers have at most $q-1$ elements (Corollary~\ref{cor:actions}), and bound the number of their orbits on $t$-tuples (Theorem~\ref{thm:tuples}).
\end{itemize}

Evans \cite[Theorem~1.1]{Eva86} proved an analogue in
infinite dimension: if $E$ is a vector space of countably infinite dimension over a
division ring, then every subgroup of $\GL(E)$ of index less than $2^{\aleph_0}$ lies
between the pointwise and the setwise stabilizer of a finite-dimensional subspace of
$E$. By a theorem of Evra, Kindler and Lifshitz
\cite[Theorem~1.2]{EKL24}, there is an absolute constant $C$ such that every subgroup of
$\SL_n(\F_q)$ of index $N$ contains a subgroup of index at most $N^C$ in $\SL_n(\F_q)$ that
is conjugate, for some integer $0\le k\le n$, to the group of the matrices
$\left(\begin{smallmatrix}1&0\\0&g\end{smallmatrix}\right)$ with $g\in\SL_{n-k}(\F_q)$. They
proved this more generally for the set $SS^{-1}SS^{-1}$ in place of the subgroup, for every
nonempty subset $S\subseteq\SL_n(\F_q)$ with $|S|=|\SL_n(\F_q)|/N$.

Guralnick, Larsen and Tiep \cite[Theorem~1.1]{GLT20} proved bounds on the degree of an
irreducible character $\chi$ of $\GL_n(\F_q)$ in terms of its level, the smallest
$j\in\Z_{\ge0}$ such that, up to multiplication by a character of degree one, $\chi$ is a
constituent of the permutation character of $\GL(V)$ on $\Hom(\F_q^j,V)$. By these bounds, for $n$ large in terms of $d$, the irreducible characters of
$\GL(V)$ of degree at most $q^{dn}$ are, up to multiplication by a character of degree
one, the irreducible constituents of the permutation character of $\GL(V)$ on
$\Hom(\F_q^d,V)$.

Kantor, Liebeck and Macpherson \cite[Proposition~1.3]{KLM89} classified the finite
primitive permutation groups whose degree is large in terms of the number of their
orbits on $5$-tuples of points. Theorem~\ref{thm:tuples} bounds the number of orbits on
$t$-tuples for transitive actions of $\GL_n(\F_q)$ that need not be primitive. For the
action on $V$, the orbit of a $t$-tuple of vectors is determined by the linear relations
between them; Ernst-West, Puder and Seidel \cite[Section~2A]{EPS24} counted
$t$-tuples of vectors in this way.

\subsection{Outline of the proofs}

Let $H\le\GL(V)$ be a subgroup of index at most $c\,q^{dn}$, as in
Theorem~\ref{thm:main}, and denote $K\defeq H\cap\SL(V)$. By
Theorem~\ref{thm:liebeck}, there are subspaces $V_1<V_2$ of $V$, invariant under
$K$, with $\dim(V_2/V_1)>2n/3$, and a subgroup $K_1\le K$ of index at most $q-1$
whose elements are block upper triangular matrices with respect to a decomposition
$V=V_1\oplus M\oplus T$ with $V_2=V_1\oplus M$. We define $A$ and $B$ by the blocks
that occur above the diagonal, and show that
$\pst{\SL(V)}AB\le K_1\le\sst{\GL(V)}AB$. An upper bound on $|K|$ then implies
$\dim A+\dim(V/B)\le d$, and by Proposition~\ref{prop:unique}, the group $H$
stabilizes $A$ and $B$. For Theorem~\ref{thm:tuples}, it suffices to consider the
action of $\GL(V)$ on the cosets of $\pst{\SL(V)}AB$, which is an action on
triples of an injective linear map $\F_q^a\to V$, a surjective linear map
$V\to\F_q^b$ and an element of $\F_q^\times$.

Proposition~\ref{prop:unique} is proved in Section~\ref{sec:groups}, and
Corollary~\ref{cor:actions} in Section~\ref{sec:corollaries}.

\section{The pair \texorpdfstring{$(A,B)$}{(A,B)}}\label{sec:groups}

\begin{observation}\label{obs:orbit}
Let $V=\F_q^n$, let $A,B\le V$ be subspaces, and denote $a\defeq\dim A$ and
$b\defeq\dim(V/B)$. Let $\varphi_0\colon\F_q^a\to V$ be an
injective linear map with image $A$, and let $\psi_0\colon V\to\F_q^b$ be a
surjective linear map with kernel $B$. Then $\pst{\GL(V)}AB$ is the
stabilizer of $(\varphi_0,\psi_0)$ for the action
$g\cdot(\varphi,\psi)=(g\varphi,\psi g^{-1})$. Indeed, for $g\in\GL(V)$, we have $g\varphi_0=\varphi_0$ if
and only if $g$ fixes $A$ pointwise, and $\psi_0g^{-1}=\psi_0$ if and only if
$\psi_0(g-1)=0$, that is, if and only if $(g-1)V\subseteq B$. In particular,
$[\GL(V):\pst{\GL(V)}AB]\le|\Hom(\F_q^a,V)\times\Hom(V,\F_q^b)|=q^{n(a+b)}$.
\end{observation}

For an $\F_q$-vector space $E$, denote by $E^*$ its dual space. For
$\F_q$-vector spaces $E_1$ and $E_2$, a vector $w\in E_1$ and $\chi\in E_2^*$,
define $w\otimes\chi\in\Hom(E_2,E_1)$ by $(w\otimes\chi)(v)\defeq\chi(v)w$.

\begin{proof}[Proof of Proposition~\ref{prop:unique}]
Let $n_1\defeq2d+1+C$ and $n\ge n_1$. We first show that $A'\subseteq A$. Denote
$P\defeq\pst{\SL(V)}AB$. The subgroup $P\cap H'$ stabilizes $A'$, and its index in $P$
is at most $[H:H\cap H']\le C$, because $P\le H$. Hence the orbit of $A'$ under $P$
consists of at most $C$ subspaces, each with at most $q^d$ elements. It follows that
the orbit $Pv$ of every $v\in A'$ has at most $C\,q^d$ elements.

Suppose that there is $v\in A'\setminus A$. Let $w\in B$ with $v\notin A+\F_qw$. There
is $\chi\in V^*$ that vanishes on $A$ and on $w$ and satisfies $\chi(v)=1$. The map
$g\defeq1+w\otimes\chi$ has determinant $1+\chi(w)=1$, fixes $A$ pointwise, and satisfies
$(g-1)V\subseteq B$; hence $g\in P$, and $v+w=gv\in Pv$. If $w\in B$ satisfies
$v\in A+\F_qw$, then $w\in A+\F_qv$, because $v\notin A$; there are at most $q^{d+1}$ such
elements $w$. Since $\dim B\ge n-d\ge d+1+C$ and $q^C\ge C+1$, we get
\[
|Pv|\ge|B|-q^{d+1}\ge q^{d+1}(q^C-1)\ge C\,q^{d+1}>C\,q^d,
\]
a contradiction. Hence $A'\subseteq A$, and by symmetry $A\subseteq A'$.

To show that $B=B'$, consider the dual space $V^*$, on which $\GL(V)$ acts by
$g\cdot f\defeq f\circ g^{-1}$. This action identifies $\GL(V)$ with $\GL(V^*)$ and $\SL(V)$
with $\SL(V^*)$. For a subspace $U\le V$, denote by $U^\perp\le V^*$ the subspace of the
functionals that vanish on $U$. An element $g\in\GL(V)$ stabilizes $U$ if and only if it
stabilizes $U^\perp$; it fixes $A$ pointwise if and only if $g\cdot f-f\in A^\perp$ for every
$f\in V^*$; and $(g-1)V\subseteq B$ if and only if $g$ fixes $B^\perp$ pointwise. Hence
$\pst{\SL(V)}AB=\pst{\SL(V^*)}{B^\perp}{A^\perp}$ and
$\sst{\GL(V)}AB=\sst{\GL(V^*)}{B^\perp}{A^\perp}$, and the same holds for $(A',B')$. Also
$\dim B^\perp+\dim(V^*/A^\perp)=\dim(V/B)+\dim A\le d$. By the first part of the proof,
applied to $V^*$ and to the pairs $(B^\perp,A^\perp)$ and $(B'^\perp,A'^\perp)$, we get
$B^\perp=B'^\perp$, that is, $B=B'$.
\end{proof}

\section{Subgroups of small index in \texorpdfstring{$\SL_n(\F_q)$}{SL\_n(F\_q)}}\label{sec:tools}

\begin{theorem}[{\cite[Proposition~5.2 and Theorem~4.1]{Lie83}}]\label{thm:liebeck}
Let $q$ be a prime power, let $n\ge6$ be an integer, with $n\ge9$ if $q=2$, let
$V=\F_q^n$, and let $K\le\SL(V)$ be a subgroup with $[\SL(V):K]<q^{2n^2/9}$.
Then there are subspaces $V_1<V_2\le V$ invariant under $K$ with
$m\defeq\dim(V_2/V_1)>2n/3$, subspaces $M,T\le V$ with $V_2=V_1\oplus M$ and
$V=V_2\oplus T$, and additive subgroups $\mathcal X\le\Hom(M,V_1)$,
$\mathcal Y\le\Hom(T,M)$ and $\mathcal Z\le\Hom(T,V_1)$ with the following
properties. Here linear maps $V\to V$ are written as block matrices with respect
to $V=V_1\oplus M\oplus T$; every element of $K$ is a block matrix
$\left(\begin{smallmatrix}p&*&*\\0&*&*\\0&0&p'\end{smallmatrix}\right)$ with
$p\in\GL(V_1)$ and $p'\in\GL(T)$, because $K$ stabilizes $V_1$ and $V_2$.
\begin{enumerate}
\item\label{item:L-invariant} For every element of $K$, with diagonal blocks
$p\in\GL(V_1)$ and $p'\in\GL(T)$ as above, and for every $\gamma\in\SL(M)$,
$x\in\mathcal X$ and $y\in\mathcal Y$, we have $x\gamma,px\in\mathcal X$ and
$\gamma y,yp'\in\mathcal Y$.
\item\label{item:L-products} For every $x\in\mathcal X$ and $y\in\mathcal Y$, we
have $xy\in\mathcal Z$.
\item\label{item:L-subgroup} The group $K$ has a subgroup $K_1$, of index
dividing $q-1$, whose elements are matrices
\begin{equation}\label{eq:liebeck-block}
\begin{pmatrix}p&x&z\\0&\gamma&y\\0&0&p'\end{pmatrix}
\end{equation}
with $p\in\GL(V_1)$, $\gamma\in\SL(M)$, $p'\in\GL(T)$, $x\in\mathcal X$,
$y\in\mathcal Y$ and $z\in\Hom(T,V_1)$. Moreover, $K_1$ contains every matrix
\eqref{eq:liebeck-block} with $p=1$, $p'=1$, $\gamma\in\SL(M)$, $x\in\mathcal X$,
$y\in\mathcal Y$ and $z\in\mathcal Z$.
\end{enumerate}
\end{theorem}

By \cite[Proposition~5.2]{Lie83}, if $n\ge6$, $q>2$ and the index of $K$ is less
than the number of subspaces of $V$ of dimension $\lfloor2n/3\rfloor$, then there are subspaces $V_1<V_2$ invariant under $K$ with
$m>\lfloor2n/3\rfloor$, hence $m>2n/3$, and a normal subgroup of $K$ that acts
trivially on $V_1$ and on $V/V_2$ and acts on $V_2/V_1$ as $\SL(V_2/V_1)$. By
\cite[Remark~1 after Proposition~5.2]{Lie83}, the same holds for $q=2$ and
$n\ge9$, and by \cite[p.~358]{Lie83}, this number of subspaces is greater than
$q^{2n^2/9}$. Since $m\ge4$, this normal subgroup satisfies the condition $(*)$
stated before \cite[Theorem~4.1]{Lie83}. That theorem is stated in a basis of $V$ that extends a basis of $V_1$ to a basis of
$V_2$ and then to a basis of $V$; the basis vectors added to $V_1$ span $M$, and
the basis vectors added to $V_2$ span $T$. Its $r$, $P$, $X$, $A$, $Z$ and $Q$ are our $m$, $p$, $x$, $\gamma$, $y$
and $p'$; its $K^{V_1}$ and $K^{V/V_2}$ are the sets of the diagonal blocks $p$
and $p'$ of the elements of $K$; and its additive groups of matrices
$\mathcal X$, $\mathcal Y$ and $\mathcal Z$ are our $\mathcal X$, $\mathcal Z$ and
$\mathcal Y$, in this order. Part~\eqref{item:L-invariant} above is
\cite[Theorem~4.1(i) and (ii)]{Lie83}, part~\eqref{item:L-products} is the first
half of \cite[Theorem~4.1(iii)]{Lie83}, and part~\eqref{item:L-subgroup} is
\cite[Theorem~4.1(v)]{Lie83}, whose matrices have the upper right block
$Y_{P,Q}+YQ$, for matrices $Y_{P,Q}$ given by that theorem and $Y$ in the group
$\mathcal Y$ there. The last sentence of part~\eqref{item:L-subgroup} is the case
$P=1$ and $Q=1$ of \cite[Theorem~4.1(v)]{Lie83}, which is allowed because the
identity satisfies the condition on $P$ and $Q$ there (see \cite[p.~354]{Lie83});
moreover, $Y_{1,1}$ is in the group $\mathcal Y$ there, because by
\cite[Theorem~4.1(iv)]{Lie83} the matrices
$\left(\begin{smallmatrix}P&Y_{P,Q}+YQ\\0&Q\end{smallmatrix}\right)$, for all $P$ and
$Q$ allowed there and all $Y\in\mathcal Y$, form a group; the identity matrix is one of
them, so $Y_{1,1}+Y=0$ for some $Y\in\mathcal Y$.

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

Let $q$ be a prime power, $d\in\Z_{\ge1}$ and $c\ge1$ a real number. Let $n_1$ be
given by Proposition~\ref{prop:unique} for $d$ and $C\defeq q-1$, and let
$n_0\ge\max\{9,n_1\}$ be an integer such that
\begin{equation}\label{eq:n0}
n-10d^2>\log_qc\quad\text{and}\quad\frac{2n^2}9-dn>\log_qc\qquad\text{for every integer }n\ge n_0.
\end{equation}
Let $n\ge n_0$, let $V=\F_q^n$, and let $H\le\GL(V)$ be a subgroup with
$[\GL(V):H]\le c\,q^{dn}$. Denote $K\defeq H\cap\SL(V)$. By the choice
\eqref{eq:n0} of $n_0$,
\[
[\SL(V):K]=[H\SL(V):H]\le[\GL(V):H]\le c\,q^{dn}<q^{2n^2/9}.
\]
Let $V_1$, $V_2$, $m$, $M$, $T$, $\mathcal X$, $\mathcal Y$, $\mathcal Z$ and
$K_1$ be given by Theorem~\ref{thm:liebeck}, and denote $s\defeq\dim V_1$ and
$t\defeq\dim T$, so that $n=s+m+t$ and $s+t<n/3$.

\subsection{The dimensions of \texorpdfstring{$V_1$}{V1} and \texorpdfstring{$T$}{T}}

We show that $s\le d$ and $t\le d$. For an integer $0\le k\le n$, the number of
$k$-dimensional subspaces of $V$ is
\begin{equation}\label{eq:gaussian}
\binom nk_{q}=\prod_{i=0}^{k-1}\frac{q^{n-i}-1}{q^{k-i}-1}\ge q^{k(n-k)},
\end{equation}
because every factor is at least $q^{n-k}$. The group $K$ stabilizes $V_1$, and
the group $\SL(V)$ acts transitively on the $s$-dimensional subspaces of $V$;
hence, by the bound \eqref{eq:gaussian}, $q^{s(n-s)}\le[\SL(V):K]\le c\,q^{dn}$.
Suppose that $s\ge d+1$. The function $k\mapsto k(n-k)$ increases for $k\le n/2$,
and $d+1\le s<n/3$, so $s(n-s)\ge(d+1)(n-d-1)$. Hence
\[
\log_qc\ge s(n-s)-dn\ge(d+1)(n-d-1)-dn=n-(d+1)^2\ge n-10d^2,
\]
which contradicts the choice \eqref{eq:n0} of $n_0$. Hence $s\le d$. In the same
way, $K$ stabilizes the $(n-t)$-dimensional subspace $V_2$, and
$\binom n{n-t}_q=\binom nt_q\ge q^{t(n-t)}$, so $t\le d$.

\subsection{The subspaces \texorpdfstring{$A$}{A} and \texorpdfstring{$B$}{B}}

Denote $V_0\defeq\sum_{x\in\mathcal X}x(M)\le V_1$ and
$T_0\defeq\bigcap_{y\in\mathcal Y}\ker y\le T$. We show that
\begin{equation}\label{eq:XY}
\mathcal X=\Hom(M,V_0)\qquad\text{and}\qquad\mathcal Y=\{y\in\Hom(T,M) : y(T_0)=0\}.
\end{equation}
By Theorem~\ref{thm:liebeck}\eqref{item:L-invariant}, the set $\mathcal X$ is an additive
subgroup of $\Hom(M,V_1)$ with $\mathcal X\gamma=\mathcal X$ for every $\gamma\in\SL(M)$. As
stated in the proof of \cite[Proposition~4.3]{Lie83} (p.~356), every such subgroup is
$\Hom(M,U)$ for a subspace $U\le V_1$; the reason is that the group $\SL(M)$ spans $\End(M)$ additively,
because $m\ge2$; hence $x(v)\otimes\chi=x\circ(v\otimes\chi)\in\mathcal X$ for every
$x\in\mathcal X$, $v\in M$ and $\chi\in M^*$, and these maps span
$\Hom(M,\sum_{x\in\mathcal X}x(M))$ additively. Then $U=\sum_{x\in\mathcal X}x(M)=V_0$, which proves the first
equality. For $\mathcal Y$, consider the dual maps $y^*\in\Hom(M^*,T^*)$, defined by
$y^*(\chi)\defeq\chi\circ y$. For $\gamma\in\SL(M)$ we have $(\gamma y)^*=y^*\gamma^*$, where
$\gamma^*(\chi)\defeq\chi\circ\gamma$, and $\gamma^*$ ranges over $\SL(M^*)$. Since $\gamma y\in\mathcal Y$ for every $y\in\mathcal Y$ and
$\gamma\in\SL(M)$, the same statement implies that
$\{y^* : y\in\mathcal Y\}=\Hom(M^*,U')$ for a subspace $U'\le T^*$. Hence $\mathcal Y$ consists
of all maps $y\in\Hom(T,M)$ that vanish on the common kernel of the functionals in
$U'$, and this common kernel is $T_0$; this proves \eqref{eq:XY}.

Moreover,
\begin{equation}\label{eq:Z}
\{z\in\Hom(T,V_1) : z(T)\subseteq V_0\text{ and }z(T_0)=0\}\subseteq\mathcal Z.
\end{equation}
Indeed, such a map $z$ is a sum of maps $v'\otimes\eta$ with $v'\in V_0$ and
$\eta\in T^*$ vanishing on $T_0$. Fix $v\in M$ and $\chi\in M^*$ with
$\chi(v)=1$. Then $v'\otimes\eta=(v'\otimes\chi)\circ(v\otimes\eta)$, where
$v'\otimes\chi\in\mathcal X$ and $v\otimes\eta\in\mathcal Y$ by the description
\eqref{eq:XY}; hence, by Theorem~\ref{thm:liebeck}\eqref{item:L-products},
$v'\otimes\eta\in\mathcal Z$, and $z\in\mathcal Z$ because $\mathcal Z$ is
additive.

Denote $A\defeq V_1\oplus T_0$ and $B\defeq V_0\oplus M$, and denote
$s_0\defeq\dim V_0$, $t_0\defeq\dim T_0$, $a\defeq\dim A=s+t_0$ and
$b\defeq\dim(V/B)=s+t-s_0$. We show that
\begin{equation}\label{eq:K1-sandwich}
\pst{\SL(V)}AB\le K_1\le\sst{\GL(V)}AB.
\end{equation}
Let $g\in\pst{\SL(V)}AB$. It fixes $V_1\subseteq A$ pointwise, so the blocks of
its first block column are $1$, $0$ and $0$, and $(g-1)V\subseteq B\subseteq V_2$,
so its last block row is $(0\ 0\ 1)$. Let $x$, $z$, $\gamma$ and $y$ be its other
blocks, as in \eqref{eq:liebeck-block}. For $v\in M$ and $w\in T$, the component
of $(g-1)(v+w)$ in $V_1$ is $x(v)+z(w)$; since $(g-1)(v+w)\in B=V_0\oplus M$ and
$V_0\le V_1$, this component is in $V_0$. Hence $x(M)\subseteq V_0$ and $z(T)\subseteq V_0$.
For $w\in T_0$, we have $w=gw=z(w)+y(w)+w$, so $z(T_0)=0$ and $y(T_0)=0$. Also
$\det\gamma=\det g=1$. By the description \eqref{eq:XY} and the inclusion
\eqref{eq:Z}, we have $x\in\mathcal X$, $y\in\mathcal Y$ and $z\in\mathcal Z$; hence,
by the last sentence of Theorem~\ref{thm:liebeck}\eqref{item:L-subgroup}, we have
$g\in K_1$.

Conversely, let $g\in K_1$. By the first sentence of
Theorem~\ref{thm:liebeck}\eqref{item:L-subgroup}, the map $g$ is a matrix
\eqref{eq:liebeck-block} with $x\in\mathcal X$ and $y\in\mathcal Y$. By
Theorem~\ref{thm:liebeck}\eqref{item:L-invariant}, we have
$p\mathcal X\subseteq\mathcal X$ and $\mathcal Yp'\subseteq\mathcal Y$; hence, by the
definitions of $V_0$ and $T_0$, we have $p(V_0)\subseteq V_0$ and
$p'(T_0)\subseteq T_0$.
For $v_1\in V_1$ and $w\in T_0$, we have $g(v_1+w)=p(v_1)+z(w)+y(w)+p'(w)\in A$,
because $y(w)=0$; for $v'\in V_0$ and $v\in M$, we have
$g(v'+v)=p(v')+x(v)+\gamma(v)\in B$, because $x(v)\in V_0$. Hence $g$ stabilizes
$A$ and $B$.

\subsection{Counting}

We show that $a+b\le d$. Every element of $K_1$ is a matrix
\eqref{eq:liebeck-block}, determined by its six blocks, and $[K:K_1]\le q-1$; by
the description \eqref{eq:XY}, $|\mathcal X|=q^{ms_0}$ and
$|\mathcal Y|=q^{m(t-t_0)}$. Hence
\begin{align*}
|K|&\le(q-1)\,|\GL(V_1)|\,|\GL(T)|\,|\SL(M)|\,|\mathcal X|\,|\mathcal Y|\,|\Hom(T,V_1)|\\
&<q^{1+s^2+t^2+st+ms_0+m(t-t_0)}\,|\SL(M)|.
\end{align*}
For $k\in\Z_{\ge1}$ we have $|\SL_k(\F_q)|=q^{k(k-1)/2}\prod_{i=2}^k(q^i-1)$.
Since $\dim M=m$, since $q^i-1\ge q^{i-1}$ for every $i\ge1$, and since
$\sum_{i=m+1}^n(i-1)=(n(n-1)-m(m-1))/2$,
\[
\frac{|\SL(V)|}{|\SL(M)|}=q^{(n(n-1)-m(m-1))/2}\prod_{i=m+1}^n(q^i-1)\ge q^{n(n-1)-m(m-1)}=q^{(s+t)(n+m-1)},
\]
where the last equality holds because $n(n-1)-m(m-1)=(n-m)(n+m-1)$ and
$n-m=s+t$. Therefore $[\SL(V):K]=|\SL(V)|/|K|>q^e$, where
\[
e\defeq(s+t)(n+m-1)-m(s_0+t-t_0)-s^2-t^2-st-1.
\]
Since $m=n-s-t$, we have $(s+t)(n+m-1)=2n(s+t)-(s+t)(s+t+1)$ and
$m(s_0+t-t_0)=n(s_0+t-t_0)-(s+t)(s_0+t-t_0)$. Hence, since
$a+b=2s+t-s_0+t_0$,
\[
e=n(a+b)-(s+t)(s+1-s_0+t_0)-s^2-t^2-st-1.
\]
Since $s,t\le d$ and $s_0\le s$, we have $s+t\le2d$ and
$1\le s+1-s_0+t_0\le s+t+1\le2d+1$; hence,
because $3d^2\ge2d+1$,
\[
e\ge n(a+b)-2d(2d+1)-3d^2-1\ge n(a+b)-10d^2.
\]
Therefore $c\,q^{dn}\ge[\SL(V):K]>q^{n(a+b)-10d^2}$. If $a+b\ge d+1$, then
$n-10d^2<\log_qc$, which contradicts the choice \eqref{eq:n0} of $n_0$. Hence
$a+b\le d$.

\subsection{The subgroup \texorpdfstring{$H$}{H}}

Let $h\in H$. Since $K$ is normal in $H$, the subgroup $hK_1h^{-1}$ is contained
in $K$; by the inclusions \eqref{eq:K1-sandwich},
$\pst{\SL(V)}{hA}{hB}\le hK_1h^{-1}\le\sst{\GL(V)}{hA}{hB}$. Since
$[K:hK_1h^{-1}]=[K:K_1]\le q-1=C$,
\[
[K_1:K_1\cap hK_1h^{-1}]\le[K:hK_1h^{-1}]\le C\quad\text{and}\quad[hK_1h^{-1}:K_1\cap hK_1h^{-1}]\le[K:K_1]\le C.
\]
Also $\dim A+\dim(V/B)=a+b\le d$, the same holds for the pair $(hA,hB)$, and
$n\ge n_1$. By Proposition~\ref{prop:unique}, applied to the subgroups $K_1$ and
$hK_1h^{-1}$, we get $hA=A$ and $hB=B$. Hence $H\le\sst{\GL(V)}AB$, and
$\pst{\SL(V)}AB\le K_1\le H$ by the inclusions \eqref{eq:K1-sandwich}; with
$a+b\le d$, this proves Theorem~\ref{thm:main}.\qed

\section{Proof of Theorem~\ref{thm:tuples}}\label{sec:tuples}

Let $q$ be a prime power, $V=\F_q^n$ for some $n\in\Z_{\ge1}$, and
$a,b\in\Z_{\ge0}$. The group $\GL(V)$ acts on the set
$\Theta\defeq\Hom(\F_q^a,V)\times\Hom(V,\F_q^b)\times\F_q^\times$
by $g\cdot(\varphi,\psi,\lambda)\defeq(g\varphi,\psi g^{-1},\det(g)\lambda)$. For
$t\in\Z_{\ge1}$ and $\vec\theta=((\varphi_i,\psi_i,\lambda_i))_{i=1}^t\in \Theta^t$, define linear
maps $\Phi_{\vec\theta}\colon(\F_q^a)^t\to V$ and $\Psi_{\vec\theta}\colon V\to(\F_q^b)^t$ by
$\Phi_{\vec\theta}(\xi_1,\ldots,\xi_t)\defeq\sum_{i=1}^t\varphi_i(\xi_i)$ and
$\Psi_{\vec\theta}(v)\defeq(\psi_1(v),\ldots,\psi_t(v))$. For every $g\in\GL(V)$, we have
$\Phi_{g\cdot \vec\theta}=g\Phi_{\vec\theta}$ and $\Psi_{g\cdot \vec\theta}=\Psi_{\vec\theta}g^{-1}$.

\begin{lemma}\label{lem:triples}
Let $t\in\Z_{\ge1}$, and let $\vec\theta,\vec\theta'\in \Theta^t$ with $\ker\Phi_{\vec\theta}=\ker\Phi_{\vec\theta'}$,
$\Psi_{\vec\theta}(V)=\Psi_{\vec\theta'}(V)$ and $\Psi_{\vec\theta}\Phi_{\vec\theta}=\Psi_{\vec\theta'}\Phi_{\vec\theta'}$. Then there is
$g\in\GL(V)$ with $\Phi_{g\cdot \vec\theta}=\Phi_{\vec\theta'}$ and $\Psi_{g\cdot \vec\theta}=\Psi_{\vec\theta'}$.
\end{lemma}

\begin{proof}
We construct $g\in\GL(V)$ with $g\Phi_{\vec\theta}=\Phi_{\vec\theta'}$ and $\Psi_{\vec\theta'}g=\Psi_{\vec\theta}$. Denote by
$I$ and $I'$ the images of $\Phi_{\vec\theta}$ and $\Phi_{\vec\theta'}$, and denote $R\defeq\ker\Psi_{\vec\theta}$ and
$R'\defeq\ker\Psi_{\vec\theta'}$. Since $\ker\Phi_{\vec\theta}=\ker\Phi_{\vec\theta'}$, there is a linear bijection
$g_1\colon I\to I'$ with $g_1\Phi_{\vec\theta}=\Phi_{\vec\theta'}$. Then
$\Psi_{\vec\theta'}g_1\Phi_{\vec\theta}=\Psi_{\vec\theta'}\Phi_{\vec\theta'}=\Psi_{\vec\theta}\Phi_{\vec\theta}$, so $\Psi_{\vec\theta'}g_1(v)=\Psi_{\vec\theta}(v)$ for
every $v\in I$, and hence $g_1(I\cap R)=I'\cap R'$. Since
$\dim R=n-\dim\Psi_{\vec\theta}(V)=\dim R'$, there is a linear bijection from a complement of
$I\cap R$ in $R$ onto a complement of $I'\cap R'$ in $R'$; together with $g_1$, it
defines a linear bijection $g_2\colon I+R\to I'+R'$ with $g_2(R)=R'$, and
$\Psi_{\vec\theta'}g_2(v)=\Psi_{\vec\theta}(v)$ for every $v\in I+R$. Let $v_1,\ldots,v_k$ be a basis of
a complement of $I+R$ in $V$. Since $\Psi_{\vec\theta}(V)=\Psi_{\vec\theta'}(V)$, there are
$v_1',\ldots,v_k'\in V$ with $\Psi_{\vec\theta'}(v_j')=\Psi_{\vec\theta}(v_j)$ for $1\le j\le k$. Let
$g\colon V\to V$ be the linear map that extends $g_2$ and satisfies $g(v_j)=v_j'$
for $1\le j\le k$. Then $g\Phi_{\vec\theta}=\Phi_{\vec\theta'}$ and $\Psi_{\vec\theta'}g=\Psi_{\vec\theta}$. Finally, $g$ is
injective: if $g(v)=0$ for some $v\in V$, then $\Psi_{\vec\theta}(v)=\Psi_{\vec\theta'}(g(v))=0$, so
$v\in R$, and $v=0$ because $g$ equals $g_2$ on $R$ and $g_2$ is injective.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:tuples}]
Let $H$ be the stabilizer of a point $\omega\in\Omega$, let $(A,B)$ be a pair given
by Theorem~\ref{thm:main} for $H$, and let $a\defeq\dim A$ and $b\defeq\dim(V/B)$, so
that $a+b\le d$. Let $\varphi_0\colon\F_q^a\to V$ be an injective linear map with
image $A$, and let $\psi_0\colon V\to\F_q^b$ be a surjective linear map with kernel
$B$. Let $\widehat\Omega\subseteq \Theta$ be the $\GL(V)$-orbit of
$\theta_0\defeq(\varphi_0,\psi_0,1)$. By Observation~\ref{obs:orbit}, the stabilizer of
$\theta_0$ is $\pst{\GL(V)}AB\cap\SL(V)=\pst{\SL(V)}AB\le H$. Hence the map
$\widehat\Omega\to\Omega$, $g\cdot \theta_0\mapsto g\omega$, is well defined, and it is a
$\GL(V)$-equivariant surjection whose fibers have $|\widehat\Omega|/|\Omega|$ elements. Applied in
every coordinate, it defines a surjection $\widehat\Omega^t\to\Omega^t$ that commutes with permuting
the coordinates, maps every orbit of $\GL(V)$ onto an orbit of $\GL(V)$, and has
fibers with $(|\widehat\Omega|/|\Omega|)^t$ elements. Hence $\GL(V)$ has at most as many orbits on
$\Omega^t$ as on $\widehat\Omega^t$, and the image in $\Omega^t$ of an orbit
$\mathcal O\subseteq \widehat\Omega^t$ has at least $|\mathcal O|\cdot|\Omega|^t/|\widehat\Omega|^t$ elements.
Therefore it suffices to prove both parts for $\widehat\Omega$ in place of $\Omega$.

\eqref{item:few-orbits} By Lemma~\ref{lem:triples}, if $\vec\theta,\vec\theta'\in \Theta^t$ satisfy
$\ker\Phi_{\vec\theta}=\ker\Phi_{\vec\theta'}$, $\Psi_{\vec\theta}(V)=\Psi_{\vec\theta'}(V)$ and
$\Psi_{\vec\theta}\Phi_{\vec\theta}=\Psi_{\vec\theta'}\Phi_{\vec\theta'}$, then the orbit of $\vec\theta$ contains an element that
differs from $\vec\theta'$ only in $\lambda_1,\ldots,\lambda_t$. Hence the number of
orbits of $\GL(V)$ on $\Theta^t$ is at most $(q-1)^t$ times the number of triples of a
subspace of $\F_q^{at}$, a subspace of $\F_q^{bt}$ and a linear map
$\F_q^{at}\to\F_q^{bt}$. For $k\in\Z_{\ge0}$, the space $\F_q^k$ has at most $q^{k^2}$
subspaces, because each of them is the image of a linear map $\F_q^k\to\F_q^k$.
Since $\widehat\Omega^t\subseteq \Theta^t$, the number of orbits of $\GL(V)$ on $\widehat\Omega^t$ is at most
$(q-1)^tq^{(a^2+b^2+ab)t^2}\le q^{d^2t^2+t}$, because $a^2+b^2+ab\le(a+b)^2\le d^2$.

\eqref{item:large-orbit} Let $\mathcal O_t$ be the set of all
$\vec\theta=((\varphi_i,\psi_i,\lambda_i))_{i=1}^t\in \Theta^t$ such that $\Phi_{\vec\theta}$ is injective,
$\Psi_{\vec\theta}$ is surjective, $\lambda_1=\cdots=\lambda_t$, and, for $1\le i,j\le t$,
\begin{equation}\label{eq:diagonal}
\psi_i\varphi_j=\begin{cases}\psi_0\varphi_0&\text{if }i=j,\\0&\text{if }i\ne j.\end{cases}
\end{equation}
The set $\mathcal O_t$ is invariant under $\GL(V)$ and under permuting the
coordinates. We show that it is an orbit of $\GL(V)$. It contains the element $((\varphi_i,\psi_i,\lambda_i))_{i=1}^t$ defined as follows. Since
$(a+b)t\le dt<n$, we may identify $V$ with
$(\F_q^a)^t\oplus(\F_q^b)^t\oplus\F_q^{n-(a+b)t}$; for $1\le i\le t$, let
$\lambda_i\defeq1$, let $\varphi_i$ be the inclusion of the $i$-th summand $\F_q^a$, and
let $\psi_i(\xi,\eta,\zeta)\defeq\psi_0\varphi_0(\xi_i)+\eta_i$ for
$\xi\in(\F_q^a)^t$, $\eta\in(\F_q^b)^t$ and $\zeta\in\F_q^{n-(a+b)t}$. Now let
$\vec\theta,\vec\theta'\in\mathcal O_t$. By the condition \eqref{eq:diagonal}, both $\Psi_{\vec\theta}\Phi_{\vec\theta}$ and
$\Psi_{\vec\theta'}\Phi_{\vec\theta'}$ map $(\xi_1,\ldots,\xi_t)$ to
$(\psi_0\varphi_0(\xi_1),\ldots,\psi_0\varphi_0(\xi_t))$. Hence, by
Lemma~\ref{lem:triples}, there is $g\in\GL(V)$ with $\Phi_{g\cdot \vec\theta}=\Phi_{\vec\theta'}$ and
$\Psi_{g\cdot \vec\theta}=\Psi_{\vec\theta'}$. Since $\lambda_1=\cdots=\lambda_t$ in both $g\cdot \vec\theta$ and $\vec\theta'$, there is
$\mu\in\F_q^\times$ such that the elements $\lambda_i$ of $\vec\theta'$ are $\mu$ times the
elements $\lambda_i$ of $g\cdot \vec\theta$. Since
$\dim\ker\Psi_{\vec\theta'}=n-bt>at=\dim\Phi_{\vec\theta'}((\F_q^a)^t)$, there are $v\in\ker\Psi_{\vec\theta'}$ and
$\chi\in V^*$ with $\chi(v)=1$ and $\chi\Phi_{\vec\theta'}=0$. The map
$g'\defeq1+(\mu-1)v\otimes\chi$ satisfies $\det g'=1+(\mu-1)\chi(v)=\mu$,
$g'\Phi_{\vec\theta'}=\Phi_{\vec\theta'}$ and $\Psi_{\vec\theta'}g'=\Psi_{\vec\theta'}$. Hence $g'g\cdot \vec\theta=\vec\theta'$, and
$\mathcal O_t$ is an orbit of $\GL(V)$. As $n>d$, the same argument for $t=1$
implies that $\mathcal O_1$ is an orbit; since $\theta_0\in\mathcal O_1$, we have $\mathcal O_1=\widehat\Omega$. For
$\vec\theta\in\mathcal O_t$, every $(\varphi_i,\psi_i,\lambda_i)$ is in $\mathcal O_1$, so
$\mathcal O_t\subseteq \widehat\Omega^t$.

It remains to bound $|\mathcal O_t|$ from below. If $g\in\GL(V)$ stabilizes
$\vec\theta\in\mathcal O_t$, then the map $g-1$ vanishes on $\Phi_{\vec\theta}((\F_q^a)^t)$, which has
dimension $at$, and its image is contained in $\ker\Psi_{\vec\theta}$, which has dimension
$n-bt$. Hence the stabilizer of $\vec\theta$ has at most $q^{(n-at)(n-bt)}$ elements. As
$\sum_{i\ge2}q^{-i}=1/(q(q-1))\le1/2$, we have
$|\GL(V)|=q^{n^2}\prod_{i=1}^n(1-q^{-i})\ge q^{n^2}(1-q^{-1})(1-\sum_{i\ge2}q^{-i})\ge q^{n^2}/4$.
Since $|\widehat\Omega|\le|\Theta|=(q-1)q^{(a+b)n}$ and $ab\le d^2$,
\[
|\mathcal O_t|\ge\frac{q^{n^2}}{4q^{(n-at)(n-bt)}}=\frac{q^{(a+b)nt}}{4q^{abt^2}}
\ge\frac{|\widehat\Omega|^t}{4(q-1)^tq^{abt^2}}\ge\frac{|\widehat\Omega|^t}{4q^{d^2t^2+t}}.\qedhere
\]
\end{proof}

\section{Proof of Corollary~\ref{cor:actions}}\label{sec:corollaries}

\begin{proof}
Let $H$ be the point stabilizer of $\Omega$ for which $A$ and $B$ are given by
Theorem~\ref{thm:main}, so that $H$ satisfies \eqref{eq:sandwich}. The subgroup
$\pst{\GL(V)}AB$ is normal in $\sst{\GL(V)}AB$, so
$J\defeq H\cdot\pst{\GL(V)}AB$ is a subgroup, and
\[
[J:H]=[\pst{\GL(V)}AB:H\cap\pst{\GL(V)}AB]\le[\pst{\GL(V)}AB:\pst{\SL(V)}AB]\le q-1.
\]
Hence the map $\GL(V)/H\to\GL(V)/J$, $gH\mapsto gJ$, is a $\GL(V)$-equivariant
surjection whose fibers have at most $q-1$ elements, and $\Omega\cong\GL(V)/H$.

Let $\varphi_0\colon\F_q^a\to V$ be an injective linear map with image $A$, and let
$\psi_0\colon V\to\F_q^b$ be a surjective linear map with kernel $B$. Let $\mathcal O$ be the $\GL(V)$-orbit of
$(\varphi_0,\psi_0)$; it consists of pairs $(\varphi,\psi)$ with $\varphi$
injective and $\psi$ surjective. For $g\in\sst{\GL(V)}AB$, define
$\kappa_1(g)\in\GL_a(\F_q)$ and $\kappa_2(g)\in\GL_b(\F_q)$ by
$g\varphi_0=\varphi_0\kappa_1(g)$ and $\psi_0g=\kappa_2(g)\psi_0$; they exist
because $g$ stabilizes $A$ and $B$. Then
$\kappa\defeq(\kappa_1,\kappa_2)\colon\sst{\GL(V)}AB\to\GL_a(\F_q)\times\GL_b(\F_q)$ is a
homomorphism, and $g\cdot(\varphi_0,\psi_0)=(\varphi_0,\psi_0)\cdot\kappa(g)$. Let
$\Gamma\defeq\kappa(J)$. For $g\in\GL(V)$ and $j\in J$, since the two actions
commute, $(g\cdot(\varphi_0,\psi_0))\cdot\kappa(j)=gj\cdot(\varphi_0,\psi_0)$;
hence $\Gamma$ preserves $\mathcal O$. An element $g\in\GL(V)$ maps
$(\varphi_0,\psi_0)$ into its $\Gamma$-orbit if and only if
$g\cdot(\varphi_0,\psi_0)=j\cdot(\varphi_0,\psi_0)$ for some $j\in J$, that is,
if and only if $g\in J\cdot\pst{\GL(V)}AB=J$, by Observation~\ref{obs:orbit}.
Hence $\GL(V)/J\cong\mathcal O/\Gamma$ as $\GL(V)$-sets.
\end{proof}

\section*{Acknowledgments}

The proofs and the text of this paper were generated by Claude Opus 5.5 and
Claude Opus 5.6 (Anthropic), in answer to a question of the author, who takes
full responsibility for them. The author checked the proof of Theorem~\ref{thm:tuples} in
an earlier form, and knows some of the rest of the paper, but not all of it. The author was partially supported by the
European Research Council (ERC) under the European Union's Horizon 2020 research
and innovation programme (grant agreement No.~882751).

\end{document}